\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,geometry,booktabs,longtable,array}
\usepackage[hidelinks]{hyperref}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\RES}{\mathrm{RES}}
\newcommand{\PP}{\mathcal P}
\newcommand{\TT}{\mathcal T}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\begin{document}
\title{Parity lifting of Boolean Hessian systems\\A smallest obstruction and a cubic lifting theorem}
\author{Robert Barritz\\{\small Prepared with substantive AI assistance}}
\date{26 October 2026\\{\small Preprint, version 1.1}}
\maketitle
\begin{abstract}
We study a parity-constrained lifting problem for functions on a Boolean cube.
The input condition requires each Boolean Hessian graph to be a disjoint union
of cliques. We call such a function a reciprocal erasure system. The desired
integer lift must satisfy every tropical incidence--Pl\"ucker relation on the
complete cube. We present an eight-point obstruction and a symbolic
integrability contradiction for it. Together with a retained exhaustive census
and explicit positive certificates through seven points, this gives the exact
minimum ground-set size eight. Equivalently, eight is the smallest size
of a function in this input class that is not the parity of an integer
gross-substitutes set function in the unrestricted convention. In contrast,
every system of Boolean algebraic degree at most three has an explicit
integer lift. Its construction follows
from an analytic structure theorem: after removing the affine part, every
interaction component has at most two classes of interchangeable variables.
The appendices give the original-height cancellation identities, the
finite completeness argument, and the full cubic structure proof. These
results are presented with candidate status under AIM-R v2.6 Accepted; their computational
and examination scopes are stated separately from the arguments.
\end{abstract}
\tableofcontents

\section{Introduction and results}
An integer function on a Boolean cube has many local three-term minimum
conditions. Even when their parities are compatible at every individual
triangle, the corresponding integer heights must be derivatives of one
function. This paper studies the obstruction created by that requirement.
The question is a congruence problem inside an existing tropical framework:
the integer heights, their parity reduction, and the chosen Boolean input
class all matter.

Let $E$ be a finite set. Write $Ui=U\cup\{i\}$, with the displayed directions
always outside $U$. For $F:2^E\to\Ftwo$ define
\begin{equation}\label{eq:boolean-hessian}
 H_U(i,j)=F(Uij)+F(Ui)+F(Uj)+F(U).
\end{equation}
All operations in this formula are in $\Ftwo$.
\begin{definition}
A \emph{reciprocal erasure system} (RES) is a function $F$ such that for
every available triple $i,j,k$ its Hessian vector
$(H_U(i,j),H_U(i,k),H_U(j,k))$ lies in
\[\PP=\{000,100,010,001,111\}.\]
Equivalently, the graph with edges $ij$ for which $H_U(i,j)=1$ is a
disjoint union of cliques, for every $U$.
\end{definition}
Indeed, a graph is a disjoint union of cliques precisely when it has no
induced path on three vertices, which here is exactly a triangle with two
ones. The historical name RES is only a name for this precise input class.
This restriction has a direct local meaning: the ordinary $0/1$
representatives of its Boolean Hessian entries already satisfy the
three-term repeated-minimum rule at every context. The lifting question
asks whether integer representatives of the same parities can be chosen
as the second derivatives of one global function.

\begin{definition}\label{def:lift}
A \emph{full integer lift} of $F$ is a function $G:2^E\to\mathbb Z$ with
$G(S)\equiv F(S)\pmod2$ for every $S$, such that
\begin{equation}\label{eq:full}
 \min_{i\in J\setminus I}\{G(Ii)+G(J\setminus\{i\})\}
 \quad\hbox{is attained at least twice}
\end{equation}
whenever $|I|+2\leq |J|$. The sets $I,J\subseteq E$ may overlap or be
nonnested. All heights are finite; they may have either sign and have no
prescribed bound or symmetry.
\end{definition}
The values at $\varnothing$ and $E$ occur in no relation; their prescribed
parities can be chosen independently.
With ranks $r=|I|+1$ and $s=|J|-1$, these are the incidence--Pl\"ucker
relations for $r\leq s$, including the same-rank Pl\"ucker relations.
They are the full-support flag-Dressian convention used throughout
\cite[Definition 4.2.1]{BEZ}. We make no assertion about realizability by
linear spaces over a field.

\begin{theorem}[Minimum obstruction]\label{thm:minimum}
Every RES on at most seven points has a full integer lift. On
$E=\{0,\ldots,7\}$ let $F_8(S)$ be bit $m(S)=\sum_{i\in S}2^i$,
numbered from the least significant bit zero, of the integer
\begin{equation}\label{eq:word}
\begin{gathered}
6358785286204857210065278689818731830924271856805347060221726306312163198984.
\end{gathered}
\end{equation}
Then $F_8$ is an RES with no full integer lift. Thus eight is the minimum
cardinality of a nonliftable RES.
\end{theorem}
The positive assertion is finite and certificate-backed. Appendix
\ref{app:census} supplies its completeness argument, normalization and
transport bridges, and the exact sizes of the retained checks. The negative
assertion uses the ordinary symbolic argument in Section~\ref{sec:obstruction}
and the original-coordinate identities in Appendix~\ref{app:transports}.
The two assertions have separate evidence chains.

\begin{theorem}[Cubic lifting]\label{thm:cubic}
Every RES of Boolean algebraic degree at most three has a full integer lift.
After its affine part is removed, each interaction component has at most two
canonical classes of variables whose transpositions preserve the function.
For each component a lift is given explicitly by its two-count truth table
and a fixed even quadratic correction.
\end{theorem}
The structural assertion is analytic, for arbitrary component sizes. The
formula and its proof appear in Section~\ref{sec:cubic}; Appendix
\ref{app:cubic} gives every structural case. No finite census or SAT
exclusion is a premise of this proof.
Here algebraic degree means the degree of the Boolean algebraic normal
form over $\Ftwo$. It is not a degree bound on the real multilinear
polynomial of the truth table or on the eventual integer lift.

\subsection{Relation to existing frameworks}
The local-to-full implication we use is an application of Lehmann's
equivalence between the ultrametric and exchange properties of ultra
valuations \cite[Definitions 4 and 6, Lemma 2, Theorem 2]{Lehmann}.
The cube equations governing integrability of discrete second derivatives
are also established tools; Balkanski and Paes Leme give a reconstruction
criterion and formula \cite[Lemmas 16--17, Corollary 18, Appendix D]{BPL}.
We spell out the sign convention and the needed bridges below. These
frameworks and the flag-Dressian relations are not proposed as new here.
Hajek gives an integer-valued construction of substitutes valuations
\cite[Algorithm 1 and Proposition 13]{Hajek}. Its updates impose no
even-increment requirement, so the stated construction does not guarantee
prescribed parity at every subset. Cardinality-dependent curvature used
to control bounded perturbations also appears in his speckled valuations
\cite[Section 6]{Hajek}. Our positive result depends on first proving the
specific Boolean cubic structure that permits a parity-preserving lift.
The contribution under investigation is the specified parity-constrained
input class, its smallest obstruction, a short forcing argument over nine
explicit computer-found transport identities, and the all-size cubic lifting result. This is a bounded
description of the claims, rather than a claim that congruence obstructions
or tropical nonrealizability first occur on eight points.
There are close conceptual precedents. Positive-gap cancellation already
proves nonsubmodularity of semigraphoids
\cite[Proposition 2.1]{HMS}; an abstract arrangement can also fail to admit
compatible metric heights \cite[Example 4.7]{HJJS}. Symbolic ultrametrics
and cographs describe tree representations of individual edge-colour data
\cite[Theorems 3.1--3.3]{HW}. Our obstruction combines prescribed parities
with integration of all context Hessians of one Boolean function. No
equivalence between the displayed example and those earlier examples is
asserted, and the general cancellation mechanism is not claimed as new.
There is also an exact reformulation in existing language: full integer
liftability is equivalently the existence of an integer gross-substitutes,
or $M^{\natural}$-concave, set function with the prescribed parity, using
the unrestricted convention explained in Proposition~\ref{prop:gs}.
This reformulation is a consequence of standard characterizations, rather
than a new class of valuations.

\section{Local minima and integrability}\label{sec:bridges}
For a real-valued function $G$ write its integer-sign Hessian as
\begin{equation}\label{eq:integer-hessian}
 h_U(i,j)=G(Uij)-G(Ui)-G(Uj)+G(U).
\end{equation}
For $a,b,c\notin U$, the three terms
$G(Ua)+G(Ubc),G(Ub)+G(Uac),G(Uc)+G(Uab)$ are a common constant plus
$h_U(b,c),h_U(a,c),h_U(a,b)$. Their minima therefore repeat exactly when
the minimum of that Hessian triangle repeats.

\begin{proposition}[Complete-cube bridge]\label{prop:local-full}
For a finite real function on the complete Boolean cube, the local
three-term repeated-minimum rule is equivalent to \eqref{eq:full}.
\end{proposition}
\begin{proof}
Every local rule is a full relation, by taking $I=U$ and $J=Uabc$.
For the converse set $v=-G$. Its pair complementarities are $-h$; a repeated
minimum for $h$ says that their maximum repeats. This is the Ultra property
of \cite{Lehmann}. Both Ultra and Exchange are invariant under adding a
constant, so normalizing $v(\varnothing)$ in applying the theorem is harmless.
The cited exchange theorem states that for $|A|\leq|B|$
and $e\in A\setminus B$ there is $f\in B\setminus A$ such that
\[v(A)+v(B)\leq v(A-e+f)+v(B-f+e).\]
Fix a term indexed by $e\in J\setminus I$ in \eqref{eq:full}, and put
$A=Ie$, $B=J-e$. The size hypothesis gives $|A|\leq|B|$ and $e\in A\setminus B$.
The exchange element belongs to $J\setminus(Ie)$ and yields
\[G(Ie)+G(J-e)\geq G(If)+G(J-f).\]
Thus each term has a different term no larger than itself. Applying this to
a minimizing term proves that the minimum repeats. Neither monotonicity
nor a sign condition on $G$ was used.
\end{proof}

\begin{proposition}[Cube integration]\label{prop:integration}
A symmetric assignment $h_U(i,j)$ is the Hessian of a function on the cube
if and only if, for every available triple,
\begin{equation}\label{eq:cube}
 h_{Uk}(i,j)-h_U(i,j)
 =h_{Uj}(i,k)-h_U(i,k)
 =h_{Ui}(j,k)-h_U(j,k).
\end{equation}
The function is unique up to a modular function
$a_0+\sum_{i\in S}a_i$. Integral assignments admit integral functions.
\end{proposition}
\begin{proof}
Necessity follows by expanding each difference into the same third
derivative. For sufficiency prescribe the empty and singleton values.
Inductively, for $|S|\geq2$ and $i,j\in S$ set
\[G(S)=G(S-i)+G(S-j)-G(S-ij)+h_{S-ij}(i,j).\]
All terms on the right have already been defined. Denote the candidate
right side for the pair $i,j$ by $R_{ij}$. With $W=S\setminus\{i,j,k\}$,
the established Hessians on proper subsets give
\begin{align*}
R_{ij}-R_{ik}
 & =G(Wik)-G(Wk)-G(Wij)+G(Wj)
       +h_{Wk}(i,j)-h_{Wj}(i,k)\\
 & =h_W(i,k)-h_W(i,j)+h_{Wk}(i,j)-h_{Wj}(i,k)=0
\end{align*}
by \eqref{eq:cube}. Thus candidates for pairs sharing a vertex agree.
The graph of pairs in $S$, adjacent
when they share a vertex, is connected. Hence this value is independent of
the selected pair. The construction proves existence, uniqueness for the
prescribed bottom values, and the assertion about integers. This is also
the discrete integrability criterion of \cite{BPL}, with the present sign.
\end{proof}

The Boolean input already satisfies these equations modulo two. That does
not select compatible integer representatives of its Hessians. As a small
illustration, $F=x_1x_2+x_1x_2x_3$ has bottom Hessian parities $(1,0,0)$
and opposite parities $(0,1,1)$. The literal $0/1$ Hessian representatives
have third differences $(-1,1,1)$ and fail \eqref{eq:cube}. Taking $G$ to
be the ordinary $0/1$ truth values of $F$ instead gives opposite Hessians
$(0,-1,-1)$ and equal third differences $-1$. This particular mismatch
can be repaired; the obstruction below cannot.

The RES condition is a chosen Boolean input restriction. We do not claim
it is necessary for the parity shadow of every integer function satisfying
the repeated-minimum rule. Integer ultrametric triangles can have other
parity patterns. The minimum in Theorem~\ref{thm:minimum} is within RES.

\subsection{Gross substitutes and normalization}
We use gross substitutes in the unrestricted finite set-function
convention of \cite[Section 2]{Lehmann}; empty-set normalization,
monotonicity and nonnegativity are not imposed. In that convention the
standard characterization is submodularity together with Ultra,
equivalently $M^{\natural}$-concavity
\cite[Theorem 3, Definition 8 and Appendix C]{Lehmann}; see also
\cite[Section 2.1]{BPL} for the local second-derivative formulation.

\begin{proposition}[Standard reformulation]\label{prop:gs}
For any Boolean function $F$ on a finite cube, a full integer lift exists
if and only if $F$ is the parity of a finite integer-valued
gross-substitutes set function in the preceding convention.
\end{proposition}
\begin{proof}
Given a lift $G$, write $h_G(U;i,j)$ for its Hessian and put
$q(S)=\binom{|S|}{2}$. Choose an even nonnegative
integer $K$ such that $h_G(U;i,j)+K\geq0$ for every available pair; take
$K=0$ when no pair exists. Every Hessian of $q$ is one, so
\[v=-G-Kq\qquad\text{has}\qquad
\partial_{ij}v(U)=-h_G(U;i,j)-K\leq0.
\]
It is submodular. The local rows are among the full rows, as in
Proposition~\ref{prop:local-full}, so $h_G$ has repeated minima.
Uniform Hessian addition and sign reversal give Ultra. The cited characterization makes $v$
gross substitutes. It is integral with parity $F$, since $K$ is even.
Conversely, if $v$ is gross substitutes, Ultra makes $-v$ satisfy every
local minimum rule. Proposition~\ref{prop:local-full} gives its full
relations, and sign reversal preserves parity.
\end{proof}

If one instead requires $v(\varnothing)=0$, exact parity demands
$F(\varnothing)=0$. Under this hypothesis subtracting the even constant
$v(\varnothing)$ preserves parity. Sufficiently large even modular
weights then make $v$ monotone and nonnegative without changing gross
substitutability or parity. For arbitrary $F$, a normalized version of
the equivalence uses $F+F(\varnothing)$, or allows a constant offset.
The stronger singleton-zero affine gauge sometimes also called
normalization requires the corresponding Boolean singleton values to
vanish as well. These conventions must not be interchanged.

\subsection{Symmetries and the input restriction}
Point permutations, Boolean affine additions and Boolean cardinality
additions preserve liftability. Indeed, integer representatives of a
cardinality addition $b$ add $b(|I|+1)+b(|J|-1)$ to every term in a full
row; the modular calculation is given in Appendix~\ref{app:census}.
Set complementation also preserves full liftability: for
$G^c(S)=G(E\setminus S)$ put $I'=E\setminus J$ and $J'=E\setminus I$.
The row has the same index set and becomes
$G(I'i)+G(J'\setminus\{i\})$, with the summands reversed.

These symmetries do not all preserve RES. For the preceding example
$F=x_1x_2+x_1x_2x_3$, complementation gives
\[F^c=x_3+x_1x_3+x_2x_3+x_1x_2x_3,
\]
whose bottom Hessian triangle is $(0,1,1)$, although $F$ is RES.
For $q(S)=\binom{|S|}{2}$, the special twist
$F\mapsto F+q\pmod2$ flips every Hessian
bit. It bijects RES with the class whose context Hessian graphs are
complete multipartite, and preserves liftability. Since the Boolean
polynomial of $q$ has degree two, the minimum-eight and cubic lifting
statements transfer to that class. The minimum cardinality of a
nonliftable Boolean function without either restriction is not
determined in this investigation; no assertion that it is eight is made.

\section{The eight-point strict cycle}\label{sec:obstruction}
The word \eqref{eq:word} specifies all 256 inputs without a normal-form
choice. Its decoded table is in Appendix~\ref{app:transports}. The retained
literal check verifies all $\binom83 2^5=1,792$ RES triangles. We now prove
the universal nonliftability statement; no bound on an unknown lift is used.

\subsection{Six unresolved minimum conditions}
Write $g_{013}=G(\{0,1,3\})$, and similarly for digit strings. In each row
of Table~\ref{tab:six}, let $x=T_1-T_0$ and $y=T_2-T_0$.
\begin{table}[htbp]\centering\small
\begin{tabular}{cclll}\toprule
Row&$U$&$T_0$&$T_1$&$T_2$\\\midrule
$B$&03&$g_{013}+g_{0357}$&$g_{035}+g_{0137}$&$g_{037}+g_{0135}$\\
$C$&23&$g_{123}+g_{2346}$&$g_{234}+g_{1236}$&$g_{236}+g_{1234}$\\
$D$&14&$g_{014}+g_{1456}$&$g_{145}+g_{0146}$&$g_{146}+g_{0145}$\\
$E$&35&$g_{035}+g_{1357}$&$g_{135}+g_{0357}$&$g_{357}+g_{0135}$\\
$F$&35&$g_{345}+g_{3567}$&$g_{356}+g_{3457}$&$g_{357}+g_{3456}$\\
$H$&06&$g_{016}+g_{0456}$&$g_{046}+g_{0156}$&$g_{056}+g_{0146}$\\\bottomrule
\end{tabular}
\caption{Six local rows, with directions respectively $(1,5,7)$,
$(1,4,6)$, $(0,5,6)$, $(0,1,7)$, $(4,6,7)$, $(1,4,5)$.}
\label{tab:six}
\end{table}
Repeated minimum says precisely that each $(x,y)$ lies on the tripod
\begin{equation}\label{eq:tripod}
\TT=\{(0,t),(t,0),(-t,-t):t\geq0\}.
\end{equation}
We use the following consequences: $x>0$ implies $y=0$; either $x<0$ or
$y<0$ implies $x=y<0$; $x=y$ implies both are nonpositive; $x-y>0$ implies
$x>0,y=0$; and $x\geq0$ implies $y\geq0$. The last includes the zero
boundary and does not assert $y=0$ there.

\subsection{Transported positive gaps}
In each mixed-parity three-term full row used below, the same-parity pair must be the repeated
minimum. Let $E_j$ be the difference of those two low terms and $A_j$ the
high term minus the first low term. Then $E_j=0$ and $A_j\geq1$. The nine
positive gaps needed here are
\begin{align*}
A_0&=g_{01}+g_{23}-g_{02}-g_{13},&
A_2&=g_{01}+g_{34}-g_{03}-g_{14},\\
A_4&=g_{01}+g_{36}-g_{03}-g_{16},&
A_6&=g_{07}+g_{23}-g_{02}-g_{37},\\
A_8&=g_{07}+g_{36}-g_{03}-g_{67},&
A_{39}&=g_{16}+g_{014}-g_{01}-g_{146},\\
A_{40}&=g_{13}+g_{145}-g_{14}-g_{135},&
A_{42}&=g_{03}+g_{234}-g_{23}-g_{034},\\
A_{44}&=g_{03}+g_{345}-g_{34}-g_{035}.&&
\end{align*}
Exact additions of the original subset heights, after the mixed ties are
imposed, give Table~\ref{tab:transport} and two balances:
\begin{equation}\label{eq:balances}
 D_H=y_H-x_B=0,\qquad
 D_F=y_F-x_F+x_E+y_C-y_E=0.
\end{equation}
\begin{table}[htbp]\centering
\begin{tabular}{cll}\toprule
&$L_i$&Equal gap sum (at least $2$)\\\midrule
0&$x_C-x_H$&$A_0+A_{42}$\\
1&$-x_B+y_C+x_D-y_D$&$A_4+A_{40}$\\
2&$y_E-y_D+x_F-y_F$&$A_4+A_{39}$\\
3&$-x_B+y_B+x_D-y_D+x_F-y_F$&$A_8+A_{40}$\\
4&$y_B-y_D+x_E+x_F-y_F$&$A_8+A_{39}$\\
5&$y_C-x_F-x_H$&$A_2+A_{44}$\\
6&$y_B-y_F-x_H$&$A_6+A_{44}$\\\bottomrule
\end{tabular}
\caption{Strict separations transported through shared subset heights.}
\label{tab:transport}
\end{table}
For example the first arbitrary-height identity is
\begin{align}\label{eq:worked-transport}
x_C-x_H={}&A_0+A_{42}+E_0-E_{14}+E_{16}+E_{30}-E_{34} \notag\\
 &{}-E_{37}+E_{50}-E_{52}-E_{53}+E_{56}.
\end{align}
Here row zero has $(I,J)=(0,123)$ and terms
$(g_{01}+g_{23},g_{02}+g_{13},g_{03}+g_{12})$, so
$E_0=g_{02}+g_{13}-g_{03}-g_{12}$.
Row 14 has $(I,J)=(0123,023456)$ and
$E_{14}=g_{01235}+g_{02346}-g_{01236}-g_{02345}$.
The remaining summands are decoded in Appendix~\ref{app:transports}.
Expanding cancels every height on the two sides of
\eqref{eq:worked-transport}; imposing $E_j=0$ gives its first strict
comparison. The appendix prints the same information for all nine
identities, including the denominator-cleared balances. In particular,
$L_1-L_2-L_3+L_4=D_F$ and the corresponding \emph{actual gap sums}
cancel. This balance is not inferred from four numerical lower bounds.

\subsection{Forcing the contradictory cycle}
Suppose a full integer lift exists. Set
$b=x_H$, $a=y_C$, $d=x_B$, and $c=y_B$.
First suppose $b\geq0$. Transport $L_0$ gives $x_C\geq b+2>0$,
so $a=0$. Transport $L_5$ gives $x_F\leq-b-2<0$, hence $x_F=y_F$.
The $D_F$ balance now gives $x_E=y_E\leq0$. Transport $L_2$
gives $y_D\leq y_E-2<0$, hence $x_D=y_D$.
Transport $L_1$ reduces to $-d\geq2$.
But $D_H$ says $d=y_H$, and the $H$ tripod with $b\geq0$ gives
$y_H\geq0$, a contradiction. We have proved $b<0$.

The $H$ tripod and $D_H$ now imply $d=y_H=b$. The $B$ tripod gives
$c=y_B=b$. Transport $L_6$ becomes $-y_F\geq2$, so $x_F=y_F<0$.
Then $L_3$ gives $x_D-y_D\geq2$, forcing $y_D=0$ and $x_D>0$.
Transport $L_4$ gives $x_E+b\geq2$, so $x_E>0$ and $y_E=0$.
Using $D_F$ again,
\[a=-x_E\leq b-2<0.\]
The $C$ tripod gives $x_C=a\leq b-2$, whereas $L_0$ gives
$x_C\geq b+2$. This contradiction proves nonliftability.
After the forced orientation, the positive excesses
$\alpha_H=-x_H$ and $\alpha_C=-x_C$ would satisfy
\[\alpha_H\geq\alpha_C+2,\qquad
  \alpha_C\geq\alpha_H+2.\]
This is the integrability cycle: local choices must respect common subset
heights, which transport incompatible strict separations.

The argument uses ranks two through five. Its six pure local conditions
are relative to a full mixed background, including same-rank rows; no
minimality in the number of conditions is asserted. It also excludes real
heights with the displayed mixed ties and strictly positive gaps, after
scaling their finite common lower bound. It does not exclude unmarked
real flag heights, such as the zero function.
Thus the failure is already incompatibility of the parity-forced ties
and strict sides over real heights. It is not an arithmetic hole in a
feasible strict real type. The short forcing proof uses the nine
explicit additions; finding those additions was computational.

\section{Cubic structure and an explicit lift}\label{sec:cubic}
Remove the affine output of a degree-at-most-three function and write
\begin{equation}\label{eq:cubic}
 f=\sum_{i<j}q_{ij}x_ix_j+\sum_{i<j<k}c_{ijk}x_ix_jx_k
 \quad\text{over }\Ftwo.
\end{equation}
Its interaction graph has edge $ij$ if $q_{ij}=1$ or $c_{ijk}=1$ for some
$k$. A transposition class consists of interchangeable variables: swapping
any two variables in the class preserves $f$. Such classes are canonical,
since preserving transpositions are transitive (conjugating $(b\ c)$
by $(a\ b)$ gives $(a\ c)$). Isolated affine-only variables are harmless.

\begin{proposition}[Analytic structure]\label{prop:structure}
For a cubic RES, every nontrivial interaction component is a clique and
has at most two transposition classes.
\end{proposition}
The full proof is Appendix~\ref{app:cubic}. It uses
$H_U(i,j)=q_{ij}+\sum_{k\in U}c_{ijk}$ and two elementary properties of
$\PP$: if $v,v+e_i\in\PP$, the other entries vanish; and a linear
subspace contained in $\PP$ has dimension at most one. Splitting according
to the quadratic clique partition then gives the stated symmetry. This
identifies the structural reason for lifting without making a finite
bound on the number of variables.

\begin{proposition}[Two-count potential]\label{prop:potential}
Suppose the nonaffine part of a Boolean function decomposes into disjoint
components, each invariant under permutations within two classes $A_C,B_C$
(one may be empty). Let $\phi_C(a,b)\in\{0,1\}$ be its ordinary truth
table as a function of the two counts. Then a full integer lift is
\begin{equation}\label{eq:potential}
G(S)=\ell(S)+\sum_C\left[
 \phi_C(a_C,b_C)+6\left\{\binom{a_C}{2}+\binom{b_C}{2}\right\}
       +2\binom{a_C+b_C}{2}\right],
\end{equation}
where $a_C=|S\cap A_C|$, $b_C=|S\cap B_C|$, and $\ell$ is an integer
modular representative of the removed affine part.
\end{proposition}
\begin{proof}
The corrections are even, so the parity is the prescribed one. A second
difference of an ordinary binary table is between $-2$ and $2$.
For a pair in the same class the two quadratic corrections contribute
$6+2=8$; its Hessian therefore lies in $[6,10]$. For a cross-class pair
they contribute $2$, giving a Hessian in $[0,4]$.
In a triangle inside one component, if all variables belong to the same
class, the three Hessians are equal by permutation symmetry. Otherwise
the two cross-class Hessians are equal and smaller than the same-class
one. The local minimum repeats in either case.
Across components, Hessians vanish. A triangle meeting exactly two
components therefore has entries $(h,0,0)$ up to order with $h\geq0$;
a triangle meeting three has three zeros. A modular addition changes no
Hessian. Thus all local rules hold. Proposition~\ref{prop:local-full}
gives all full relations. The formula itself is a potential, so there is
no separate integrability assumption to verify.
\end{proof}
Combining Propositions~\ref{prop:structure} and \ref{prop:potential}
proves Theorem~\ref{thm:cubic}, including empty classes, two-point
components and affine-only functions. For smaller ground sets the
unavailable triangle conditions are simply vacuous.

For one component with a single class, this is the familiar fact that every symmetric
valuation is ultra \cite[Section 9.1]{Lehmann}: its uncorrected count table
has three equal Hessians on each available triangle. Proposition~\ref{prop:potential}
requires only the stated component symmetries, and no RES hypothesis.
Across components the nonnegative curvature is still needed for the
stated gluing proof. This includes a triangle containing two variables
from an uncorrected symmetric component and one affine-only or isolated
variable: its entries have the form $(h,0,0)$, which requires $h\geq0$.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Mathematical scope and further directions}
The minimum statement concerns the RES input class, finite complete cube
support, parity modulo two and unrestricted integral heights. It does not
classify all congruence shadows of flag Dressians or assert field
realizability. The cubic theorem has no size restriction. The present
paper does not assert lifting for all degree-four systems, a general
integrability classification, or an obstruction classification. Those
directions remain separate from this paper.

\subsection{Standard, status, and proof coverage}
This candidate preprint follows AIM-R v2.6 Accepted
\cite{AIMR}. It makes no established-status or formal-verification claim.
The eight-point proof consists of the written forcing argument and nine
exact original-height additions. Retained Python and separately
implemented exact-integer checks cover its literal input, rows and
additions. The positive minimum bound depends on the complete seven-point
census, its quotient-completeness argument, explicit transports and every
full relation on every declared positive vector. Appendix~\ref{app:census}
distinguishes these roles. The cubic proof selected here is the analytic
structure argument, followed by the explicit potential; it does not
inherit verification from the alternative finite-label exclusion proof.
Claude (Anthropic) and GPT systems provided adversarial AI review of
earlier drafts; the accompanying report records its scope.

\subsection{AI assistance and actual human roles}
Robert Barritz directed the investigation and retains responsibility for
release and corrections. GPT systems assisted with the mathematics,
computation and writing. The recorded human role does not include a
qualified proof examination of every principal argument.

\subsection{Tools and computational resources}
The retained finite work uses exact Boolean and integer arithmetic in
Python, explicit certificate files, and separately implemented checks;
some historical discovery and cross-checks used native solvers. The
decisive positive certificates are literal integer vectors, rather than
solver assertions. The selected cubic proof requires no solver. The
report records tool versions, execution evidence and reproduction details.

\subsection{Supporting material, rights, and declarations}
The accompanying support archive is
\begin{center}\small
\texttt{res\_parity\_lifting\_support\_v1\_1.zip}.
\end{center}
Start with \texttt{ENTRY\_GUIDE.md} and the \emph{Verification and
Reproducibility Report} (\texttt{VERIFICATION\_\allowbreak REPORT.md}).
The package contains the TeX sources,
Verification and Reproducibility Report, coverage and publication
profiles, exact source identities, and a curated record of the retained
scientific entry points and certificates. The report distinguishes
identity checks, prior executions and new document-only checks.
The original article and accompanying original code and data are offered
under CC0 1.0; cited third-party works retain their rights.
This work received no specific external funding. The author declares
no relevant financial or competing interests.

\subsection{Corrections}
Corrections may be reported through
\url{https://tally.so/r/XxVr7O}. Robert Barritz controls the disposition
and any public correction. Exact submitted or released editions and
substantive correction history are to be preserved rather than overwritten.

\appendix
\section{Original-height data for the obstruction}\label{app:transports}
\subsection{The literal Boolean input}
For clarity, the following table decodes the fixed word in
\eqref{eq:word}. Its row $r$ and column $c$, both numbered from zero,
give $F_8(S)$ when $m(S)=16r+c$. The mask convention is
$m(S)=\sum_{i\in S}2^i$. This table is a presentation of that word,
not a further predicate test.
\begin{center}\small
\begin{tabular}{r|*{16}{c}}
\toprule
$r\backslash c$&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\\midrule
0&0&0&0&1&0&0&0&0&0&0&0&1&0&0&0&1\\
1&0&0&0&0&1&1&1&0&0&0&0&1&1&0&0&1\\
2&0&0&0&0&1&1&1&0&0&0&0&1&1&0&0&1\\
3&1&1&1&0&0&1&1&0&1&0&0&1&1&0&0&0\\
4&0&0&0&1&0&0&0&1&0&1&1&0&0&1&1&0\\
5&0&0&0&1&1&0&0&1&0&1&1&0&0&1&0&1\\
6&0&0&0&1&1&0&0&1&0&1&1&0&0&0&1&1\\
7&1&0&0&0&1&0&0&0&0&1&1&1&0&0&0&0\\
8&0&1&1&1&0&0&0&1&0&1&1&0&0&1&1&0\\
9&0&0&0&1&1&0&0&1&0&1&1&0&0&0&1&1\\
10&0&0&0&1&1&0&0&1&0&1&1&1&0&1&1&1\\
11&1&0&0&1&1&0&1&0&0&1&1&1&0&0&0&0\\
12&0&1&1&0&0&1&1&1&1&0&0&1&1&0&0&0\\
13&0&1&1&0&0&1&1&1&1&0&0&0&1&1&1&1\\
14&0&1&1&0&0&1&1&1&1&0&0&0&1&1&1&1\\
15&0&1&1&1&0&0&0&0&0&1&1&1&0&0&0&0\\
\bottomrule\end{tabular}\end{center}
\subsection{Original mixed incidences and their phases}
In each row below the terms retain their original order $T_0,T_1,T_2$.
The phase is the triple of their prescribed parities, computed in the
retained scientific record. The low indices $l_0,l_1$ and high index $h$
define $E_j=T_{l_0}-T_{l_1}$ and $A_j=T_h-T_{l_0}$.
Thus $E_j=0$ and $A_j\geq1$ in an integer lift. Digit strings denote
subsets, including $0=\{0\}$; they do not denote integers in this table.
All three terms are the original full incidence terms for the displayed
$(I,J)$, in increasing order of the available element. The numbering is
inherited from the retained witness. Missing indices are unused rows.
The table lists precisely the 56 mixed rows used by the additions below.
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rllp{7.2cm}}
\caption{Original mixed rows. In the second column $(I,J)$ is followed by
the phase and the low/high term indices.}\label{tab:original-rows}\\
\toprule $j$&$(I,J)$&phase; $l_0,l_1;h$&$T_0,T_1,T_2$ (top to bottom)\\\midrule
\endfirsthead
\toprule $j$&$(I,J)$&phase; $l_0,l_1;h$&$T_0,T_1,T_2$ (top to bottom)\\\midrule
\endhead
\bottomrule\endfoot
0&$(0,123)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01}+g_{23}\\g_{02}+g_{13}\\g_{03}+g_{12}\end{aligned}\)\\[6pt]
1&$(0,126)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01}+g_{26}\\g_{02}+g_{16}\\g_{06}+g_{12}\end{aligned}\)\\[6pt]
2&$(0,134)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01}+g_{34}\\g_{03}+g_{14}\\g_{04}+g_{13}\end{aligned}\)\\[6pt]
3&$(0,135)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01}+g_{35}\\g_{03}+g_{15}\\g_{05}+g_{13}\end{aligned}\)\\[6pt]
4&$(0,136)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01}+g_{36}\\g_{03}+g_{16}\\g_{06}+g_{13}\end{aligned}\)\\[6pt]
5&$(0,234)$&$010;\ 0,2;1$&\(\begin{aligned}g_{02}+g_{34}\\g_{03}+g_{24}\\g_{04}+g_{23}\end{aligned}\)\\[6pt]
6&$(0,237)$&$001;\ 0,1;2$&\(\begin{aligned}g_{02}+g_{37}\\g_{03}+g_{27}\\g_{07}+g_{23}\end{aligned}\)\\[6pt]
7&$(0,267)$&$001;\ 0,1;2$&\(\begin{aligned}g_{02}+g_{67}\\g_{06}+g_{27}\\g_{07}+g_{26}\end{aligned}\)\\[6pt]
8&$(0,367)$&$001;\ 0,1;2$&\(\begin{aligned}g_{03}+g_{67}\\g_{06}+g_{37}\\g_{07}+g_{36}\end{aligned}\)\\[6pt]
9&$(0123,012467)$&$011;\ 1,2;0$&\(\begin{aligned}g_{01234}+g_{01267}\\g_{01236}+g_{01247}\\g_{01237}+g_{01246}\end{aligned}\)\\[6pt]
10&$(0123,012567)$&$011;\ 1,2;0$&\(\begin{aligned}g_{01235}+g_{01267}\\g_{01236}+g_{01257}\\g_{01237}+g_{01256}\end{aligned}\)\\[6pt]
11&$(0123,013457)$&$011;\ 1,2;0$&\(\begin{aligned}g_{01234}+g_{01357}\\g_{01235}+g_{01347}\\g_{01237}+g_{01345}\end{aligned}\)\\[6pt]
12&$(0124,013456)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01234}+g_{01456}\\g_{01245}+g_{01346}\\g_{01246}+g_{01345}\end{aligned}\)\\[6pt]
13&$(0125,013456)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01235}+g_{01456}\\g_{01245}+g_{01356}\\g_{01256}+g_{01345}\end{aligned}\)\\[6pt]
14&$(0123,023456)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01234}+g_{02356}\\g_{01235}+g_{02346}\\g_{01236}+g_{02345}\end{aligned}\)\\[6pt]
15&$(0123,023457)$&$010;\ 0,2;1$&\(\begin{aligned}g_{01234}+g_{02357}\\g_{01235}+g_{02347}\\g_{01237}+g_{02345}\end{aligned}\)\\[6pt]
16&$(0125,023456)$&$101;\ 0,2;1$&\(\begin{aligned}g_{01235}+g_{02456}\\g_{01245}+g_{02356}\\g_{01256}+g_{02345}\end{aligned}\)\\[6pt]
17&$(0134,023457)$&$010;\ 0,2;1$&\(\begin{aligned}g_{01234}+g_{03457}\\g_{01345}+g_{02347}\\g_{01347}+g_{02345}\end{aligned}\)\\[6pt]
18&$(0135,023456)$&$010;\ 0,2;1$&\(\begin{aligned}g_{01235}+g_{03456}\\g_{01345}+g_{02356}\\g_{01356}+g_{02345}\end{aligned}\)\\[6pt]
19&$(0135,034567)$&$110;\ 0,1;2$&\(\begin{aligned}g_{01345}+g_{03567}\\g_{01356}+g_{03457}\\g_{01357}+g_{03456}\end{aligned}\)\\[6pt]
20&$(0124,123456)$&$101;\ 0,2;1$&\(\begin{aligned}g_{01234}+g_{12456}\\g_{01245}+g_{12346}\\g_{01246}+g_{12345}\end{aligned}\)\\[6pt]
21&$(0124,123457)$&$011;\ 1,2;0$&\(\begin{aligned}g_{01234}+g_{12457}\\g_{01245}+g_{12347}\\g_{01247}+g_{12345}\end{aligned}\)\\[6pt]
22&$(0125,123457)$&$011;\ 1,2;0$&\(\begin{aligned}g_{01235}+g_{12457}\\g_{01245}+g_{12357}\\g_{01257}+g_{12345}\end{aligned}\)\\[6pt]
23&$(0134,123456)$&$010;\ 0,2;1$&\(\begin{aligned}g_{01234}+g_{13456}\\g_{01345}+g_{12346}\\g_{01346}+g_{12345}\end{aligned}\)\\[6pt]
24&$(0135,123457)$&$001;\ 0,1;2$&\(\begin{aligned}g_{01235}+g_{13457}\\g_{01345}+g_{12357}\\g_{01357}+g_{12345}\end{aligned}\)\\[6pt]
25&$(0234,123456)$&$101;\ 0,2;1$&\(\begin{aligned}g_{01234}+g_{23456}\\g_{02345}+g_{12346}\\g_{02346}+g_{12345}\end{aligned}\)\\[6pt]
26&$(0234,123457)$&$110;\ 0,1;2$&\(\begin{aligned}g_{01234}+g_{23457}\\g_{02345}+g_{12347}\\g_{02347}+g_{12345}\end{aligned}\)\\[6pt]
27&$(0345,134567)$&$100;\ 1,2;0$&\(\begin{aligned}g_{01345}+g_{34567}\\g_{03456}+g_{13457}\\g_{03457}+g_{13456}\end{aligned}\)\\[6pt]
28&$(0345,234567)$&$011;\ 1,2;0$&\(\begin{aligned}g_{02345}+g_{34567}\\g_{03456}+g_{23457}\\g_{03457}+g_{23456}\end{aligned}\)\\[6pt]
29&$(0,0123)$&$110;\ 0,1;2$&\(\begin{aligned}g_{01}+g_{023}\\g_{02}+g_{013}\\g_{03}+g_{012}\end{aligned}\)\\[6pt]
30&$(0,0134)$&$101;\ 0,2;1$&\(\begin{aligned}g_{01}+g_{034}\\g_{03}+g_{014}\\g_{04}+g_{013}\end{aligned}\)\\[6pt]
31&$(0,0135)$&$101;\ 0,2;1$&\(\begin{aligned}g_{01}+g_{035}\\g_{03}+g_{015}\\g_{05}+g_{013}\end{aligned}\)\\[6pt]
32&$(0,0136)$&$011;\ 1,2;0$&\(\begin{aligned}g_{01}+g_{036}\\g_{03}+g_{016}\\g_{06}+g_{013}\end{aligned}\)\\[6pt]
33&$(0,0137)$&$010;\ 0,2;1$&\(\begin{aligned}g_{01}+g_{037}\\g_{03}+g_{017}\\g_{07}+g_{013}\end{aligned}\)\\[6pt]
34&$(0,0146)$&$110;\ 0,1;2$&\(\begin{aligned}g_{01}+g_{046}\\g_{04}+g_{016}\\g_{06}+g_{014}\end{aligned}\)\\[6pt]
35&$(0,0156)$&$110;\ 0,1;2$&\(\begin{aligned}g_{01}+g_{056}\\g_{05}+g_{016}\\g_{06}+g_{015}\end{aligned}\)\\[6pt]
37&$(1,0123)$&$110;\ 0,1;2$&\(\begin{aligned}g_{01}+g_{123}\\g_{12}+g_{013}\\g_{13}+g_{012}\end{aligned}\)\\[6pt]
38&$(1,0135)$&$101;\ 0,2;1$&\(\begin{aligned}g_{01}+g_{135}\\g_{13}+g_{015}\\g_{15}+g_{013}\end{aligned}\)\\[6pt]
39&$(1,0146)$&$110;\ 0,1;2$&\(\begin{aligned}g_{01}+g_{146}\\g_{14}+g_{016}\\g_{16}+g_{014}\end{aligned}\)\\[6pt]
40&$(1,1345)$&$100;\ 1,2;0$&\(\begin{aligned}g_{13}+g_{145}\\g_{14}+g_{135}\\g_{15}+g_{134}\end{aligned}\)\\[6pt]
42&$(3,0234)$&$100;\ 1,2;0$&\(\begin{aligned}g_{03}+g_{234}\\g_{23}+g_{034}\\g_{34}+g_{023}\end{aligned}\)\\[6pt]
43&$(3,0236)$&$010;\ 0,2;1$&\(\begin{aligned}g_{03}+g_{236}\\g_{23}+g_{036}\\g_{36}+g_{023}\end{aligned}\)\\[6pt]
44&$(3,0345)$&$100;\ 1,2;0$&\(\begin{aligned}g_{03}+g_{345}\\g_{34}+g_{035}\\g_{35}+g_{034}\end{aligned}\)\\[6pt]
45&$(3,0356)$&$010;\ 0,2;1$&\(\begin{aligned}g_{03}+g_{356}\\g_{35}+g_{036}\\g_{36}+g_{035}\end{aligned}\)\\[6pt]
46&$(3,0357)$&$010;\ 0,2;1$&\(\begin{aligned}g_{03}+g_{357}\\g_{35}+g_{037}\\g_{37}+g_{035}\end{aligned}\)\\[6pt]
48&$(013,012357)$&$011;\ 1,2;0$&\(\begin{aligned}g_{0123}+g_{01357}\\g_{0135}+g_{01237}\\g_{0137}+g_{01235}\end{aligned}\)\\[6pt]
49&$(014,012456)$&$011;\ 1,2;0$&\(\begin{aligned}g_{0124}+g_{01456}\\g_{0145}+g_{01246}\\g_{0146}+g_{01245}\end{aligned}\)\\[6pt]
50&$(015,012456)$&$011;\ 1,2;0$&\(\begin{aligned}g_{0125}+g_{01456}\\g_{0145}+g_{01256}\\g_{0156}+g_{01245}\end{aligned}\)\\[6pt]
51&$(035,012357)$&$010;\ 0,2;1$&\(\begin{aligned}g_{0135}+g_{02357}\\g_{0235}+g_{01357}\\g_{0357}+g_{01235}\end{aligned}\)\\[6pt]
52&$(045,012456)$&$010;\ 0,2;1$&\(\begin{aligned}g_{0145}+g_{02456}\\g_{0245}+g_{01456}\\g_{0456}+g_{01245}\end{aligned}\)\\[6pt]
53&$(123,012346)$&$100;\ 1,2;0$&\(\begin{aligned}g_{0123}+g_{12346}\\g_{1234}+g_{01236}\\g_{1236}+g_{01234}\end{aligned}\)\\[6pt]
54&$(135,012357)$&$010;\ 0,2;1$&\(\begin{aligned}g_{0135}+g_{12357}\\g_{1235}+g_{01357}\\g_{1357}+g_{01235}\end{aligned}\)\\[6pt]
55&$(145,012456)$&$010;\ 0,2;1$&\(\begin{aligned}g_{0145}+g_{12456}\\g_{1245}+g_{01456}\\g_{1456}+g_{01245}\end{aligned}\)\\[6pt]
56&$(234,012346)$&$011;\ 1,2;0$&\(\begin{aligned}g_{0234}+g_{12346}\\g_{1234}+g_{02346}\\g_{2346}+g_{01234}\end{aligned}\)\\[6pt]
57&$(345,034567)$&$011;\ 1,2;0$&\(\begin{aligned}g_{0345}+g_{34567}\\g_{3456}+g_{03457}\\g_{3457}+g_{03456}\end{aligned}\)\\[6pt]
58&$(356,034567)$&$100;\ 1,2;0$&\(\begin{aligned}g_{0356}+g_{34567}\\g_{3456}+g_{03567}\\g_{3567}+g_{03456}\end{aligned}\)\\[6pt]
\end{longtable}\endgroup
\subsection{Seven transport identities and two balances}
The $L_i$ are the left sides of Table~\ref{tab:transport};
$D_H=y_H-x_B$ and $D_F=y_F-x_F+x_E+y_C-y_E$.
Every equality below is an identity for arbitrary original heights,
before any tie $E_j=0$ is imposed. The positive scale on the left clears
all denominators. These are direct transcriptions of the retained exact
additions. Together with Table~\ref{tab:original-rows}, they permit
inspection without a change of height coordinates.

\begin{equation}\begin{aligned}
1 L_{0}={}&A_{0}  + A_{42}  + E_{0}  - E_{14}  + E_{16}  + E_{30}  - E_{34}\\
&{}- E_{37}  + E_{50}  - E_{52}  - E_{53}  + E_{56}
\end{aligned}\end{equation}
\begin{equation}\begin{aligned}
3 L_{1}={}&3 A_{4}  + 3 A_{40}  + 3 E_{1}  + 3 E_{3}  - 2 E_{9}  + E_{10}  + E_{11}\\
&{}- E_{12}  - E_{13}  - E_{14}  + 3 E_{15}  + E_{17}  - E_{18}  - 2 E_{21}\\
&{}+ E_{22}  - E_{23}  + E_{24}  + 2 E_{25}  - 2 E_{26}  - E_{27}  + 2 E_{28}\\
&{}+ 3 E_{29}  - 3 E_{31}  - 3 E_{32}  - 3 E_{37}  + 3 E_{38}  - 3 E_{39}  + 3 E_{43}\\
&{}+ 3 E_{48}  - 3 E_{49}  - 3 E_{51}  + 3 E_{56}
\end{aligned}\end{equation}
\begin{equation}\begin{aligned}
1 L_{2}={}&A_{4}  + A_{39}  - E_{12}  + E_{20}  - E_{23}  + E_{24}  - E_{27}\\
&{}+ E_{45}  + E_{54}  - E_{55}  - E_{57}
\end{aligned}\end{equation}
\begin{equation}\begin{aligned}
3 L_{3}={}&3 A_{8}  + 3 A_{40}  + 3 E_{3}  - 3 E_{6}  + 3 E_{7}  - E_{9}  + 2 E_{10}\\
&{}+ 2 E_{11}  - 2 E_{12}  - 2 E_{13}  + E_{14}  + 2 E_{17}  - 2 E_{18}  - E_{21}\\
&{}+ 2 E_{22}  - 2 E_{23}  + 2 E_{24}  + E_{25}  - E_{26}  - 2 E_{27}  + E_{28}\\
&{}- 3 E_{31}  - 3 E_{32}  + 3 E_{33}  + 3 E_{38}  - 3 E_{39}  + 3 E_{45}  - 3 E_{46}\\
&{}+ 3 E_{48}  - 3 E_{49}  - 3 E_{57}
\end{aligned}\end{equation}
\begin{equation}\begin{aligned}
1 L_{4}={}&A_{8}  + A_{39}  + E_{0}  - E_{1}  + E_{3}  + E_{8}  - E_{12}\\
&{}+ E_{20}  - E_{23}  + E_{24}  - E_{27}  - E_{31}  + E_{33}  + E_{38}\\
&{}+ E_{45}  - E_{46}  + E_{54}  - E_{55}  - E_{57}
\end{aligned}\end{equation}
\begin{equation}\begin{aligned}
3 L_{5}={}&3 A_{2}  + 3 A_{44}  + 3 E_{0}  + 3 E_{2}  - E_{9}  - E_{10}  + 2 E_{11}\\
&{}+ E_{12}  + E_{13}  - 2 E_{14}  + 3 E_{16}  + 2 E_{17}  - 2 E_{18}  + 3 E_{19}\\
&{}- E_{21}  - E_{22}  + E_{23}  - E_{24}  + E_{25}  - E_{26}  + E_{27}\\
&{}+ E_{28}  + 3 E_{29}  - 3 E_{34}  - 3 E_{37}  + 3 E_{43}  - 3 E_{45}  + 3 E_{50}\\
&{}- 3 E_{52}  + 3 E_{56}  + 3 E_{57}  - 3 E_{58}
\end{aligned}\end{equation}
\begin{equation}\begin{aligned}
1 L_{6}={}&A_{6}  + A_{44}  + E_{5}  + E_{11}  - E_{15}  + E_{16}  + E_{17}\\
&{}- E_{18}  + E_{19}  + E_{33}  - E_{34}  - E_{46}  + E_{50}  + E_{51}\\
&{}- E_{52}  - E_{58}
\end{aligned}\end{equation}
\begin{equation}\begin{aligned}
3 D_{F}={}&- 3 E_{37}  + 3 E_{38}  + 3 E_{3}  - 3 E_{45}  - 3 E_{31}  + 3 E_{0}  + 3 E_{43}\\
&{}+ 3 E_{29}  - E_{21}  - E_{9}  + E_{23}  + E_{12}  - E_{24}  - E_{26}\\
&{}+ E_{27}  + E_{28}  - 3 E_{51}  + 3 E_{15}  + 3 E_{56}  - 2 E_{14}  - E_{10}\\
&{}- E_{11}  - E_{17}  + E_{13}  + E_{25}  + E_{18}  - E_{22}  + 3 E_{57}
\end{aligned}\end{equation}
\begin{equation}\begin{aligned}
3 D_{H}={}&3 E_{35}  - 3 E_{31}  - 3 E_{49}  - E_{9}  + 2 E_{10}  + 2 E_{22}  - E_{21}\\
&{}- 3 E_{51}  + 3 E_{15}  - E_{26}  + 3 E_{48}  + 3 E_{52}  + E_{13}  + E_{18}\\
&{}- E_{17}  - 2 E_{23}  - 2 E_{12}  - 3 E_{16}  + 2 E_{24}  + E_{25}  + E_{14}\\
&{}- E_{11}  - 2 E_{27}  + E_{28}
\end{aligned}\end{equation}
The strict cycle uses these identities together with the six pure local
rows in Table~\ref{tab:six}. The retained context carries three additional
mixed rows, but no unreferenced row is a premise of any displayed addition.
These additions and the written forcing proof have different roles:
exact coefficient cancellation establishes the transported premises,
whereas the tripod argument proves their universal incompatibility.

\section{Completeness and positive certificates through seven points}\label{app:census}

This appendix supplies the finite lower bound in the minimum-eight theorem.
The argument has three logically distinct parts: a complete recursion for
the Boolean inputs, an exact quotient by point permutations, and positive
integer certificates for every quotient representative.  The checks of
the integer certificates use all defining flag relations directly; no
local-to-full exchange theorem is needed for this lower bound.

\subsection{The normalized finite domain}

Let $[n]=\{0,\ldots,n-1\}$.  All Boolean functions in the census have domain
$2^{[n]}$, including the empty and full sets.  For $T\subseteq[n]$ and
distinct $i,j\notin T$, put
\[
 H^F_T(i,j)=F(T)+F(T+i)+F(T+j)+F(T+i+j)\quad\text{in }\Ftwo.
\]
Here $T+i$ means $T\cup\{i\}$.  The function is an $\RES$ precisely when
the three Hessian entries of every available triangle contain other than
exactly two ones.  Equivalently, the graph on $[n]\setminus T$ with edge
set $\{ij:H^F_T(i,j)=1\}$ is a disjoint union of cliques.  Indeed, a graph
is a disjoint union of cliques if and only if it has no induced path on
three vertices.  Its clique partition includes isolated vertices as
singleton blocks.

We call $F$ normalized when
\[
 F(\varnothing)=F(\{i\})=0\qquad(i\in[n]).
\]
There is no other constraint on its truth table.  In particular, there is
no degree, symmetry, connectedness, or prescribed top-layer assumption.
The encoding used for the finite certificates is
\[
 m(S)=\sum_{i\in S}2^i,\qquad
 w(F)=\sum_{S\subseteq[n]} F(S)\,2^{m(S)},
\]
where each Boolean value is represented by $0$ or $1$.  Thus the bit in
position $m(S)$, with the least significant bit in position zero, is
$F(S)$.  A height vector has entry $g[m(S)]=G(S)$.

Every Boolean function has a unique normalization obtained by adding its
affine part at the empty set and singletons.  Specifically, let
\[
 c=F(\varnothing),\qquad
 d_i=F(\{i\})+F(\varnothing)\quad\text{in }\Ftwo,
\]
and define the integer modular function
\begin{equation}\label{eq:census-modular}
 M(S)=c+\sum_{i\in S}d_i,
\end{equation}
using the representatives $c,d_i\in\{0,1\}$.  Then
$F_0=F+M\pmod 2$ is normalized and has the same Boolean Hessians as $F$.
The normalization therefore preserves the $\RES$ condition.  The passage
back to arbitrary affine parts will also preserve every full flag relation,
as proved below.

\subsection{A complete one-point recursion}

The recursion is described explicitly because a list of successful lift
searches would not establish completeness of the input universe.  Write
$\mathcal R_n$ for the set of normalized labelled $\RES$ functions on
$[n]$.  Adjoin a new point $x$ and split a normalized function into its
two faces:
\[
 A(T)=F(T),\qquad C(T)=F(T+x)\qquad(T\subseteq[n]).
\]
The lower face $A$ is normalized.  The upper face satisfies
$C(\varnothing)=F(\{x\})=0$, but its singleton values need not vanish.
It therefore has a unique decomposition
\begin{equation}\label{eq:census-upper}
 C(T)=C_0(T)+\ell(T),\qquad
 \ell(T)=\sum_{i\in T}\lambda_i\quad\text{in }\Ftwo,
\end{equation}
with $C_0$ normalized.  Define the available Boolean gradient by
$\partial_i A(T)=A(T)+A(T+i)$ for $i\notin T$, and let
$\mathcal B_T(A)$ be the clique partition of the lower Hessian graph at
$T$.

\begin{lemma}[One-point extension rule]\label{lem:census-recursion}
For a fixed $A\in\mathcal R_n$, all normalized $\RES$ extensions by $x$
are obtained, uniquely, by choosing $C_0\in\mathcal R_n$ and a linear
function $\ell$ as in \eqref{eq:census-upper} such that, for every
$T\subseteq[n]$, the set
\begin{equation}\label{eq:census-neighbors}
 N_T=\{i\notin T:
       \partial_i A(T)+\partial_i C_0(T)+\lambda_i=1\}
\end{equation}
is empty or exactly one block of $\mathcal B_T(A)$.  In particular, the
support of $\ell$ is empty or one block of $\mathcal B_\varnothing(A)$.
\end{lemma}

\begin{proof}
If $F$ is an extension, its lower and upper faces satisfy all their old
triangle conditions.  Thus $A$ is an old $\RES$, and $C_0$ is an old
$\RES$ because removing a linear function does not change a Hessian.
At a base $T$ not containing $x$, direct expansion gives
\[
 H^F_T(i,x)=A(T)+A(T+i)+C(T)+C(T+i)
           =\partial_i A(T)+\partial_i C_0(T)+\lambda_i.
\]
Hence $N_T$ is exactly the set of old neighbors of $x$.

A vertex can be adjoined to a union of cliques while retaining that
property exactly when its neighborhood is empty or a whole single block.
For necessity, if its neighborhood meets two blocks, two neighbors in
different blocks and the new vertex give a triangle with exactly two
edges.  If it meets a block only partly, a neighbor and a nonneighbor in
that block give another such triangle.  These are the only failures:
adjoining the vertex to an entire block enlarges that clique, and an
empty neighborhood adds a singleton block.  This proves the required
condition and its sufficiency for triangles having $x$ as a direction.

For completeness of the sufficiency argument, triangles with base
containing $x$ are precisely upper-face triangles and are valid because
$C_0\in\mathcal R_n$.  Triangles with neither base nor directions
containing $x$ are lower-face triangles and are valid because
$A\in\mathcal R_n$.  The remaining triangles are the mixed ones just
treated.  This exhausts all triangle conditions.

At $T=\varnothing$ both normalized gradients vanish, so
$N_\varnothing=\{i:\lambda_i=1\}$.  This gives the asserted restriction
on $\ell$.  At a base with at most one old available point the block
condition is automatic, consistently with the absence of a mixed
triangle.  Finally, $C$ determines its singleton coefficients $\lambda_i$
and then determines $C_0$; different parameter pairs cannot produce the
same extension of $A$.
\end{proof}

An exhaustive algorithm now has a finite, explicit use list.  For each
$A\in\mathcal R_n$, enumerate every $C_0\in\mathcal R_n$, enumerate the
empty support and all blocks of $\mathcal B_\varnothing(A)$ for $\ell$,
and retain exactly the pairs passing \eqref{eq:census-neighbors} at every
base.  Lemma~\ref{lem:census-recursion} proves both that every retained
table is valid and that every valid table occurs once for the fixed
lower face.  Starting from the unique normalized one-point function
gives the following exact labelled counts:
\begin{equation}\label{eq:census-counts}
\begin{array}{c|rrrrrrr}
 n&1&2&3&4&5&6&7\\\hline
 |\mathcal R_n|&1&2&10&114&2\,886&176\,192&37\,451\,626.
\end{array}
\end{equation}
For example, at one point the sole lower clique block is a singleton;
the two choices of $\ell$ give the two normalized functions on a pair.

At the last step one need only extend a canonical representative of each
six-point lower orbit, provided the upper function $C_0$ still ranges over
\emph{all} $176\,192$ labelled old functions.  Every seven-point function
can have its deletion relabelled to such a lower representative.  If
$\mathcal E(A)$ is the extension set for a fixed lower $A$, relabelling
the old coordinates gives a bijection between extension sets for
isomorphic lowers.  Consequently
\begin{equation}\label{eq:census-weighted-lowers}
 |\mathcal R_7|
 =\sum_{A\in\mathcal R_6/\mathfrak S_6}
       \frac{6!}{|\operatorname{Aut}(A)|}\,|\mathcal E(A)|.
\end{equation}
There are $2\,514$ lower orbits; the unweighted sum
$\sum_A|\mathcal E(A)|$ is $712\,664$, and
\eqref{eq:census-weighted-lowers} gives $37\,451\,626$.
The unweighted number is a count with canonical deletion, not a count of
seven-point permutation orbits.

These numbers were obtained in a completed solver-free regeneration of
the recursion.  A separately structured enumeration using literal
forbidden Hessian patterns gave matching sorted-upper-set digests for
every one of the $2\,514$ lower cases.  That comparison is corroborating
finite evidence.  Native terminal assertions from that solver enumeration
are not used as a substitute for Lemma~\ref{lem:census-recursion} and the
solver-free exhaustive computation.

\subsection{Distinguished deletions and a complete permutation quotient}

The second step identifies seven-point point-permutation classes without
assuming that a discovery traversal reached them all.  For a normalized
seven-point function $F$ and a distinguished point $e$, relabel the other
six points by $[6]$.  This yields a lower truth table $A$ and upper truth
table $C$, with $C(T)=F(T+e)$.  First carry $A$ to its least six-point
truth word $a$ under all $6!$ permutations.  Carry $C$ by the same
permutation, and then minimize its truth word over the entire group
$\operatorname{Aut}(a)$.  Denote the resulting upper word by $c$ and set
\begin{equation}\label{eq:census-marked-form}
 D_e(F)=a+2^{64}c,\qquad
 D(F)=\min_{e\in[7]}D_e(F).
\end{equation}
The minimization of $c$ uses the unnormalized upper table itself, not
only its normalized part.  The order in the last minimum is the ordinary
integer order of the encoded seven-point truth words.

\begin{lemma}[Complete deletion invariant]\label{lem:census-deletions}
The word $D_e(F)$ is independent of all choices in the lower
canonicalization and is a complete invariant of the function with its
distinguished point.  The word $D(F)$ is a complete invariant under
$\mathfrak S_7$.
\end{lemma}

\begin{proof}
Any two permutations carrying a lower table to $a$ differ, after that
identification, by an element of $\operatorname{Aut}(a)$.  They therefore
give the same minimum upper word.  Conversely, equal lower and upper
canonical words identify the two entire truth tables, with their
distinguished points identified.  Thus equality of $D_e$ values is
equivalent to an isomorphism respecting the distinguished points.

A permutation of all seven points merely permutes the seven marked
isomorphism types in \eqref{eq:census-marked-form}, so it preserves their
minimum.  If two minima agree, choose a distinguished point attaining
each minimum.  Their marked canonical tables are identical, and the
corresponding identifications compose to a permutation carrying one
original function to the other.
\end{proof}

For completeness one must also know the sizes of these actual orbits.
Here it is essential to distinguish an automorphism of the lower table
from an automorphism of the entire marked function.  In computing
$D_e(F)$, let $m_e$ be the number of lower automorphisms carrying the
already transported upper table to its minimum $c$.  These minimizers
form a coset of the subgroup fixing that upper table.  It follows that
\begin{equation}\label{eq:census-marked-stabilizer}
 m_e=|\operatorname{Aut}(F)_e|,
\end{equation}
where the right-hand side is the stabilizer of the distinguished point
in the automorphism group of the \emph{full} function.

Suppose $w(F)=D(F)$ and take the point $x=6$ in this canonical table.
The construction ensures $D_x(F)=w(F)$.  By
Lemma~\ref{lem:census-deletions}, the points $e$ for which
$D_e(F)=w(F)$ are precisely the orbit of $x$ under
$\operatorname{Aut}(F)$.  If their number is $t$, orbit--stabilizer and
\eqref{eq:census-marked-stabilizer} give
\begin{equation}\label{eq:census-full-stabilizer}
 |\operatorname{Aut}(F)|
 =t\,|\operatorname{Aut}(F)_x|
 =\sum_{e:D_e(F)=w(F)}m_e.
\end{equation}
Equivalently, for each such $e$ there are $m_e$ automorphisms carrying
$e$ to $x$; these disjoint choices partition the full group.  Using only
the lower automorphism order in this formula would in general be wrong.

The completed direct quotient check performed the following finite
operations.  It partitioned the full six-point census by all $720$ point
permutations, checked closure and the lower orbit--stabilizer equalities,
and obtained the same $2\,514$ lower classes.  For each proposed
seven-point representative it checked normalization and all $560$
literal Hessian triangles, formed every $D_e$, checked that the truth
word equalled $D(F)$, and counted every $m_e$ directly.  Distinct
canonical truth words then prove disjointness of the proposed orbits.
The result was $60\,672$ classes, with
\begin{equation}\label{eq:census-orbit-sum}
 \sum_{F\text{ in the representative list}}
    \frac{7!}{|\operatorname{Aut}(F)|}=37\,451\,626.
\end{equation}
For reference, the complete orbit-size distribution is
\[
\begin{array}{r|r@{\qquad}r|r}
\text{orbit size}&\text{number}&\text{orbit size}&\text{number}\\\hline
1&64&210&7\,720\\
7&422&315&2\,298\\
21&914&420&13\,836\\
30&32&630&6\,918\\
35&1\,228&840&3\,564\\
42&1\,602&1\,260&8\,178\\
70&450&2\,520&3\,254\\
105&6\,584&5\,040&424\\
140&3\,184&&
\end{array}
\]
The $33\,976\,320$ literal triangle checks establish membership of all
representatives.  Thus their disjoint orbits form a subset of
$\mathcal R_7$ whose size, by \eqref{eq:census-orbit-sum}, equals the
complete count \eqref{eq:census-weighted-lowers}.  There is no room for
an omitted orbit.  As a further recorded consistency check, summing the
number of distinct $D_e(F)$ values over representatives gives
$231\,318$ classes under the subgroup fixing one point.

This quotient verification uses direct permutations and deletion normal
forms.  It does not rely on the orbit traversal, stabilizer routines, or
chosen transports that produced the initial representative list.

\subsection{Literal transports and full integer certificates}

The positive certificate contains $20\,117$ seed functions $B$, each with
an explicit signed integer vector $g_B$ of length $128$.  Each of the
$60\,672$ orbit representatives $F$ carries a seed index, an actual point
permutation $\pi$, and a function
$b:\{0,\ldots,7\}\to\{0,1\}$ with $b(0)=b(1)=0$.  The certified identity
is the following equality of Boolean functions:
\begin{equation}\label{eq:census-transport}
 F(S)=B(\pi^{-1}S)+b(|S|)\pmod 2
       \qquad(S\subseteq[7]).
\end{equation}
It is checked at all $128$ subsets for each record, for
$7\,766\,016$ literal truth coordinates in total.  The permutation is
checked to be a bijection, and the gauge is checked to be constant on
every cardinality level.  Consequently a seed lift gives the explicit
candidate lift
\begin{equation}\label{eq:census-height-transport}
 G_F(S)=g_B(\pi^{-1}S)+b(|S|).
\end{equation}
No assertion about a quotient by a larger transformation group is
needed: the individual identities \eqref{eq:census-transport} are the
entire bridge from the seed set to the representative set.

For clarity, the positive check uses the full defining relations.  For
each $1\leq r\leq s\leq6$, each $I\subseteq[7]$ of size $r-1$, and each
$J\subseteq[7]$ of size $s+1$, it checks that
\begin{equation}\label{eq:census-full-row}
 \min_{i\in J\setminus I}
       \bigl(g_B(I+i)+g_B(J-i)\bigr)
 \quad\text{is attained at least twice}.
\end{equation}
There is no containment or disjointness requirement on $I,J$.  Equal
ranks supply the Pl\"ucker relations, and different ranks supply the
flag incidences.  Duplicate monomials remain distinct indexed terms;
in particular, tautological two-term rows impose no extra restriction.
All ranks $1\leq r\leq s\leq6$ are included. A row with
$|J\setminus I|=2$ has its two indexed terms equal and is tautological;
no omitted rank is needed in the stated complete-cube definition.

Enumerating all the indicated $I,J$ gives
\begin{equation}\label{eq:census-row-count}
 \sum_{r=1}^{6}\sum_{s=r}^{6}
       \binom{7}{r-1}\binom{7}{s+1}=3\,473
\end{equation}
rows per vector.  Every one of the $20\,117$ vectors passed every row,
for $69\,866\,341$ full-row checks. The same consolidated file,
\texttt{SEVEN\_LIFTS.jsonl}, was checked for all $128$ prescribed parities
per vector by the retained sealed-packet \texttt{QUICK\_VERIFY.py} run.
Its record \texttt{lift14\_actual\_zip\_verified.json} identifies the successful
core verification of complete seven-point integer flag lifting;
the subordinate report binds the exact receipt and vector-file hashes.
This is the parity/full-row join on the same vectors; the earlier root
witness receipt alone checked a different collection of input files. The
$560$ short three-term rows per vector were checked separately, giving
$11\,265\,520$ such checks; that smaller figure is not the full-row
coverage count.

Point permutations preserve the full row family.  Adding a cardinality
function $k(|S|)$ adds $k(r)+k(s)$ to every term of
\eqref{eq:census-full-row}, so preserves its repeated minimum.  Adding
a modular function $M$ as in \eqref{eq:census-modular} likewise adds the
common quantity
\[
 2c+\sum_{j\in I}d_j+\sum_{j\in J}d_j.
\]
This calculation remains valid when $I$ and $J$ overlap.  Therefore
\eqref{eq:census-height-transport} is a full integer lift, as is its
transport to any labelled member of the representative's permutation
orbit.  Although the retained seed vectors happen to have absolute
heights at most $31$, neither this bound nor a symmetry ansatz is a
hypothesis of the theorem or of the certificate checks.  Heights in the
lifting problem are arbitrary signed, unbounded integers.

\subsection{Composition, smaller ground sets, and evidence scope}

The four finite components are joined at exact data identities.  The
quotient and transport checks use the same representative certificate;
the full-row check requires that its set of seed truth words equal
exactly the seed set in that certificate.  Every transport refers to a
seed having a complete vector.  The separate composition examination
also compared the representative truth-word sets and checked each
transport coordinate directly.  Hence success on a merely declared
positive stream cannot conceal an omitted seed, representative, or
orbit.  The supplementary crosswalk identifies the exact certificate,
vector file, checker sources, and completed receipts for these joins.

\begin{proposition}\label{prop:census-seven-lifts}
Every $\RES$ function on at most seven points admits a full integer
flag-Dressian lift with its prescribed pointwise parity.
\end{proposition}

\begin{proof}
For a normalized seven-point function, the recursion and weighted orbit
count give membership in the orbit of a certified representative.
Its literal seed transport, the checked seed vector, and preservation
of all full rows give a lift.  For a normalized function $F$ on a
smaller ground set $E$, extend to a seven-point set $E'$ by
$F'(S)=F(S\cap E)$.  The old Hessian entries are unchanged and each new
direction has zero Hessian entries, so every new vertex is isolated
and $F'$ is an $\RES$.  Restrict a full lift of $F'$ to $2^E$.
Every required full relation on $E$ is one of the checked relations on
$E'$, so the restriction is a full lift of $F$.  This includes the
vacuous cases on zero or one point.  Finally normalize an arbitrary
input, apply the preceding construction, and add the integer modular
function \eqref{eq:census-modular}.  Its parity restores the original
input, and its common contribution to each row preserves every flag
relation.
\end{proof}

The finite evidence reported here consists of the retained, completed
computations and their exact input bindings.  The mathematical
completeness bridges are Lemmas~\ref{lem:census-recursion} and
\ref{lem:census-deletions}, the stabilizer identity
\eqref{eq:census-full-stabilizer}, and the explicit preservation
calculations.  The decisive finite checks use Boolean tables and exact
integer arithmetic; the solver-free replay requires only the Python
standard library and the retained source and data.  Discovery solver
successes, numerical height bounds, file hashes, and agreement between
AI examinations are not substitutes for these bridges or checks.

The census and positive theorem retain their candidate assurance status.
Detailed review and execution records are provided in the accompanying
Verification and Reproducibility Report.

\section{Analytic structure of cubic systems}\label{app:cubic}
We prove Proposition~\ref{prop:structure} in full. All coefficients and
Hessians in this appendix are Boolean, unless explicitly stated otherwise.
After removing the affine part write $f$ as in \eqref{eq:cubic}. Then
\begin{equation}\label{eq:cubic-hessian}
 H_U(i,j)=q_{ij}+\sum_{k\in U}c_{ijk}.
\end{equation}
Two elementary observations will be used repeatedly:
\begin{enumerate}
\item If $v$ and $v+e_i$ both belong to $\PP$, the other two coordinates
of $v$ are zero.
\item A linear subspace contained in $\PP$ has dimension at most one.
Indeed, the sum of any two distinct nonzero vectors of $\PP$ has weight two.
\end{enumerate}
Setting all coordinates outside one interaction component to zero
preserves RES and the coefficients of that component. We can therefore
work component by component.

\subsection{Interaction components are cliques}
Suppose $ab$ and $bc$ interact but $ac$ does not. Thus $q_{ac}=0$ and
every coefficient $c_{acr}$ vanishes. On contexts
$U\subseteq E\setminus\{a,b,c\}$,
$A(U)=H_U(a,b)$ and $B(U)=H_U(b,c)$ are nonzero affine functions. They are nonzero
because a coefficient witnessing either interaction cannot be the
vanishing coefficient $c_{abc}$. Their one-sets are disjoint: a common
one would produce the forbidden triangle $(1,0,1)$.
Neither function can be constant one. If their nonzero linear parts were
different, the joint linear map would be onto $\Ftwo^2$, giving a common
one. Hence the linear parts coincide and the constants are opposite.
In particular
\[q_{ab}+q_{bc}=1,\qquad c_{abx}=c_{bcx}=1\]
for some $x$ outside $a,b,c$.
For the triangle $(a,b,x)$, adjoining $c$ toggles only the $bx$ entry.
Observation 1 forces its bottom $ab$ entry to be zero, so $q_{ab}=0$.
For the triangle $(b,c,x)$, adjoining $a$ similarly toggles only $bx$
and forces $q_{bc}=0$. This contradicts their opposite constants.
Interaction is therefore transitive along paths, proving that every
component is a clique. We henceforth work on one such component $E$.
The bottom quadratic graph $q$ is a union of cliques, by RES at $U=\varnothing$.

\subsection{Two four-direction rules}
\begin{lemma}[Rule I]\label{lem:ruleI}
Let $a,b$ lie in one quadratic clique and $x,y$ outside that clique.
Put $p=q_{xy}$ and
\[u=c_{abx},\quad v=c_{aby},\quad s=c_{axy},\quad t=c_{bxy}.
\]
Then $s=t=d$. If $d=1$, then $u=v=0$. If $d=0$ and $p=0$, $u,v$
cannot both be one. If $d=0$ and $p=1$, then $u=v$.
\end{lemma}
\begin{proof}
The four singleton-base triangles give
\[(u,v,p+s),\quad(u,v,p+t),\quad(1+u,s,t),\quad(1+v,s,t)\in\PP.
\]
If $s\ne t$, the last two force $u=v=1$. The first two then force
$p+s=p+t=1$, a contradiction. Thus $s=t=d$. If $d=1$, the last two
force $u=v=0$. If $d=0$, the first two give precisely the remaining
assertions, according to whether $p=0$ or $p=1$.
\end{proof}

\begin{lemma}[Rule II]\label{lem:ruleII}
Let $a,b,c$ lie in one quadratic clique and $x$ outside it. Put
$k=c_{abc}$, $u=c_{abx}$, $v=c_{acx}$, $w=c_{bcx}$. If $k=1$,
then $u=v=w=0$. If $k=0$, then $u=v=w$. In particular a nonzero
coefficient with two clique points and $x$ forces $k=0$.
\end{lemma}
\begin{proof}
The four relevant triangles are
\[(1+k,u,v),\quad(1+k,u,w),\quad(1+k,v,w),
\quad(1+u,1+v,1+w).\]
When $k=1$, the first three permit at most one of $u,v,w$ to be one,
and the last excludes exactly one. When $k=0$, the first three force
all three equal. This proves the claims directly from $\PP$.
\end{proof}
As the pair graph of a clique is connected by pairs sharing a vertex,
Rule II makes $c_{abx}$ independent of the pair $a,b$ within a clique.
For a clique of size two there is just one pair.

\subsection{Empty quadratic graph}
Suppose $q=0$ and view the nonzero cubic coefficients as a 3-uniform
hypergraph. Every four-set has zero, one or four hyperedges. Indeed,
two or three hyperedges on four vertices give a vertex of degree two,
which is a forbidden singleton-base Hessian triangle.
For a pair $ab$ in an edge, let
\[C_{ab}=\{a,b\}\cup\{x:c_{abx}=1\}.
\]
This is a complete cubic block. Two edges $abx,aby$ force $axy,bxy$.
For three outside points $x,y,z$ the four-set $axyz$ then has three known
edges and forces $xyz$. Thus every pair in an edge lies in a unique
maximal complete block, and different maximal blocks meet in at most one
point.
They cannot meet even in one point $a$. Otherwise choose $b,c$ in one
block minus $a$, and $d,e$ in the other. At base $\{c,e\}$ the triangle
$(a,b,d)$ has entries $(1,1,0)$ in pair order $(ab,ad,bd)$.
The first two ones come from $abc$ and $ade$; every other contributing
mixed triple is absent by uniqueness of a block containing its
within-block pair. This contradicts RES. The maximal blocks are
therefore disjoint. Since the interaction component is connected, it is
one complete cubic block. The function is fully symmetric on $E$.

\subsection{Complete quadratic graph}
Suppose $q$ is complete and set $c'_{ijk}=1+c_{ijk}$. At a singleton
base the Hessian entries are the incident $c'$ coefficients. The same
four-set argument shows that the $c'$ hypergraph consists of maximal
complete blocks meeting in at most one point.
Let $B$ be one such block. Suppose two distinct points $x,y$ are outside
$B$. The pair $xy$ lies in at most one $c'$ block, denoted $C_{xy}$ if
it exists, and this block meets $B$ in at most one point. Choose distinct
$i,j\in B$ avoiding that possible point, and $b\in B\setminus\{i,j\}$.
This is possible because $|B|\geq3$. At base $U=\{b,x\}$,
\eqref{eq:cubic-hessian} gives on the available triple $(i,j,y)$
\[H_U(i,j)=0,\qquad H_U(i,y)=1,\qquad H_U(j,y)=1.
\]
For $ij$, exactly $ijb$ contributes a $c'$ edge. For $iy$ and $jy$,
the triple through $b$ would extend $B$, and the triple through $x$
was excluded by choosing $i,j$ outside $C_{xy}$. The common term
$1+|U|$ equals one in $\Ftwo$. This proves the displayed contradiction.
Consequently every nonempty block misses at most one point of $E$.
There is at most one block: two blocks of size at least three and each
missing at most one point would meet in at least two points (the cases
$|E|<4$ allow only the single complete block).
Thus $c'$ is empty, complete on $E$, or complete on $E$ minus one point.
The first two cases are fully symmetric. The third has a symmetric block
and one exceptional point. Each case has at most two transposition classes.
If $|E|<3$ there is no cubic coefficient and the claim is immediate.

\subsection{A proper nontrivial quadratic clique}
The remaining quadratic graph is neither empty nor complete. Choose a
quadratic clique $A$ of maximum size, with $|A|\geq2$, and put
$B=E\setminus A$. No quadratic edge crosses from $A$ to $B$.
Rule II makes $c_{abx}$ independent of $a,b\in A$; call this value $e_x$.
Rule I makes $c_{axy}$ independent of $a\in A$; call it $d_{xy}$.
The same rule gives
\begin{equation}\label{eq:ed-rules}
\begin{split}
d_{xy}=1&\ \Longrightarrow\ e_x=e_y=0,\\
q_{xy}=1&\ \Longrightarrow\ e_x=e_y,\\
q_{xy}=0&\ \Longrightarrow\ (e_x,e_y)\ne(1,1).
\end{split}
\end{equation}
Thus $J=\{x\in B:e_x=1\}$, when nonempty, is one whole quadratic clique:
all points of a clique have the same $e$, and two points of $J$ must be
quadratically adjacent.

\subsubsection{\texorpdfstring{Some $e_x$ is one}{Some e(x) is one}}
Suppose $x\in J$ and $y\in B\setminus J$. Then $q_{xy}=d_{xy}=0$.
Choose distinct $a,b\in A$. The bottom triangle $(a,x,y)$ is $000$ and
the column supplied by $b$ in its affine Hessian map is $(1,0,0)$.
Since the bottom value is zero and $U$ ranges over every subset of the
remaining coordinates, the image is precisely the $\Ftwo$-span of those
columns. It is a linear subspace contained in $\PP$. Observation 2 forces
every other column to be zero or $(1,0,0)$. In particular $c_{xyz}=0$
for all $z$ outside $\{a,x,y\}$; the coefficient with $z=a$ is also
$d_{xy}=0$. The pair $xy$ has no interaction, contradicting the clique
property of the interaction component. Hence $B=J$ is one quadratic
clique and all $d_{xy}=0$.
If $|A|\geq3$, Rule II gives $c_{abc}=0$ for every triple in $A$.
If also $|B|\geq2$, choose distinct $a,b,c\in A$ and $x,y\in B$.
At base $\{c,y\}$ the triangle $(a,b,x)$ has entries $(0,1,1)$:
the $ab$ entry is $1+0+1=0$, and both cross entries are $0+1+0=1$.
This is impossible. Therefore $B$ is a singleton when $|A|\geq3$.
When $|A|=2$, maximality gives $|B|\leq2$.
In either case every existing coefficient depends only on membership
in $A,B$: $q$ is complete on both classes with no cross edge,
$c_{AAB}=1$, $c_{ABB}=0$, and no uncontrolled cubic type remains.
Permutations within $A$ and within $B$ preserve $f$.

\subsubsection{\texorpdfstring{Every $e_x$ is zero}{Every e(x) is zero}}
Let $D$ be the graph on $B$ whose edges have $d_{xy}=1$.
It covers $B$: otherwise a point $x$ would have no interaction with any
$a\in A$, since the cross quadratic coefficient and every coefficient
with two $A$ points are zero.
The graph $D$ is a matching. To see this, take $d_{xy}=1$ and distinct
$a,b\in A$. For the triangle $(a,x,y)$, adjoining $b$ toggles only its
$xy$ entry. At every base avoiding these four directions, observation 1
forces the $ax$ and $ay$ entries to vanish. Taking the base $\{z\}$,
with $z\in B\setminus\{x,y\}$, gives $d_{xz}=d_{yz}=0$.
Thus each $D$ edge is isolated.

There cannot be two such edges $xy$ and $zw$. Suppose first $q_{xz}=0$.
The bottom triangle $(a,x,z)$ is zero. Its column from $y$ has form
$(1,0,t)$ and its column from $w$ has form $(0,1,s)$, in pair order
$(ax,az,xz)$. Membership in $\PP$ forces $t=s=0$.
The bottom is zero and the Hessian map is affine in the context, so its
value at $\{y,w\}$ is the sum of the two columns. This is the forbidden
vector $(1,1,0)$.
Hence $q_{xz}=1$. Repeating with $y,z$ gives $q_{yz}=1$; since the
quadratic graph is a union of cliques, $q_{xy}=1$. At base $\{a\}$ the
triangle $(x,y,z)$ now has entries
\[q_{xy}+d_{xy}=0,\quad q_{xz}+d_{xz}=1,\quad q_{yz}+d_{yz}=1,
\]
another contradiction. Therefore $B$ is exactly one $D$ edge $\{x,y\}$.
If $|A|\geq3$, choose $a,b,c\in A$. At base $\{c,x\}$ the two cross
entries of the triangle $(a,b,y)$ are one. Its $ab$ entry is
$1+c_{abc}$, so RES forces $c_{abc}=0$. For $|A|=2$ no such triple
exists. The entire polynomial is consequently
\[f=E_2(A)+q_{xy}x_xx_y+E_1(A)x_xx_y,
\]
where $E_r(A)$ is the elementary symmetric Boolean polynomial of degree
$r$ in the coordinates of $A$. It is symmetric separately on $A$ and
$\{x,y\}$, giving at most two classes.

\subsection{Exhaustion and boundary cases}
The three quadratic possibilities (empty, complete, or a proper largest
clique) exhaust every interaction component. In the last possibility the
two cases $J\ne\varnothing$ and $J=\varnothing$ exhaust all coefficients.
Each gives a partition into at most two sets whose internal permutations
preserve $f$; the canonical transposition classes may merge these sets,
and hence there are at most two. All selections of three or more labels
were made only under explicit size hypotheses. Components of size two
are symmetric, and isolated variables belong to the removed affine part.
Together with the two-count potential \eqref{eq:potential}, this completes
the analytic cubic lifting proof.

\end{document}